\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\usepackage{pict2e,xcolor}
\definecolor{ink}{RGB}{25,52,83}
\definecolor{accent}{RGB}{0,117,110}
\definecolor{greyline}{RGB}{150,158,168}
\newcommand{\runningtitle}{Sharp Helly numbers for continuous selections}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Sharp Helly Numbers for Continuous Selections},
  pdfkeywords={Helly number, continuous selection, Cantor-Bendixson derivative, polyhedral norms}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\sel}{\mathcal S}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ninf}[1]{\lVert #1\rVert_\infty}
\newcommand{\RR}{\mathscr R}
\begin{document}
\title{Sharp Helly Numbers for Continuous Selections}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A finite family of closed convex constraints on a continuous map
from a nonempty compact metric space $K$ to $\mathbb R^d$ is
feasible if one map satisfies them all. We determine how many
constraints one must test at a time, keeping each constraint on
all of $K$. The sharp number is the largest product
$\prod_{i=1}^r(1+a_i)$ over positive integer partitions of $d$
for which the Cantor--Bendixson derivative $K^{(r-1)}$ is
nonempty. It ranges from $d+1$ to $2^d$. Equal-radius balls attain
the bound for norms obtained by cutting the coordinate cube with
one continuously varying symmetric slab, with arbitrarily small
distortion. For a feasible system we also determine the sharp test
size for extending prescribed data on a closed set. Only the
accumulation levels approaching that set from outside matter.
Finally, on every infinite $K$ with $d\ge2$, controlling the
oscillation of a solution uniformly by that of the given test
solutions requires $2^d$ constraints, even for equal-radius balls
in the fixed Euclidean norm.
\end{abstract}


\section{Introduction}

Convex constraints can admit a solution at every parameter without
admitting a continuous choice of solutions. For instance, conditions
along two sequences approaching the same point can force the first
coordinate to have opposite signs and stay away from zero. How many
of the original constraints are needed to detect such a failure?

Let $K$ be a nonempty compact metric space and let $d,N\ge1$ be integers.
For $i\in[N]=\{1,\dots,N\}$ let $F_i(s)$ be a closed convex subset
of $\R^d$ for each $s\in K$. We allow empty sets and impose no
regularity on the dependence of $F_i$ on $s$. Write
\[
 A_I(s)=\bigcap_{i\in I} F_i(s),\qquad
 \sel_I=\{f\in C(K,\R^d): f(s)\in A_I(s)\text{ for every }s\in K\}.
\]
The empty intersection is $\R^d$. A test on $I$ asks whether
$\sel_I\ne\varnothing$. The parameter space stays fixed throughout. Different tests may use
different functions.
Let $H_K(d)$ be the least integer $h$ such that for every finite
system, feasibility of all tests with $|I|\le h$ implies
$\sel_{[N]}\ne\varnothing$.

Put $K^{(0)}=K$ and let $K^{(j+1)}$ consist of the accumulation
points of $K^{(j)}$. Only finite derivatives are used. Define
\[
 b(s)=\sup\{j\ge0:s\in K^{(j)}\},\qquad
 b(K)=\sup_{s\in K} b(s).
\]
These depths may be infinite. For example, the interval $[0,1]$
survives every finite derivative. For nonnegative integers $m,j$ put
\begin{equation}\label{eq:P}
 P(m,j)=\max\left\{\prod_{\nu=1}^j(1+a_\nu):
             a_\nu\in\N_0,\quad \sum_{\nu=1}^j a_\nu\le m\right\}.
\end{equation}
We use $P(m,0)=1$ and $P(m,\infty)=2^m$, with $\infty+1=\infty$. Indeed,
$1+a\le2^a$ for integers $a\ge0$, and $j\ge m$ allows $m$ ones.

\begin{theorem}[Continuous feasibility]\label{thm:main}
For every nonempty compact metric space $K$,
\begin{equation}\label{eq:main}
 \boxed{\ H_K(d)=P(d,b(K)+1)=(a+1)^{r-u}(a+2)^u\ },
\end{equation}
where $r=\min\{d,b(K)+1\}$ and $d=ar+u$ with $0\le u<r$.
For every $\eta>0$ this number is attained by a minimally
infeasible family of equal-radius balls in $C(K,\R^d)$ with norm
\begin{equation}\label{eq:norm}
 \|f\|=\max_{s\in K}\|f(s)\|_s,\qquad
 \|v\|_s=\max\{\ninf v,|\ell(s)v|\},\qquad
 \|\ell(s)\|_1\le 1+\eta,
\end{equation}
where $\ell$ is one continuous row vector on $K$. Here
$\ninf v=\max_i|v_i|$. Minimal infeasibility means that the balls
have empty intersection but deleting any one of them makes the
intersection nonempty.
\end{theorem}

In the ball examples $F_i(s)=\{v:\|v-a_i(s)\|_s\le R\}$ with
continuous centers $a_i$ and a single radius $R>0$. We have
$\ninf v\le\|v\|_s\le(1+\eta)\ninf v$ throughout $K$. Thus even
an arbitrarily small change from the maximum norm can affect the
number of constraints required.

To evaluate \eqref{eq:P}, use $\sum_\nu a_\nu=m$ if $j>0$. Moving a
unit from a part to one smaller by at least two increases the
product. Thus the parts are as equal as possible, including zeros
when $j>m$. A finite $K$ gives the classical $d+1$. A convergent sequence of distinct points with its limit gives $\lfloor(d+2)^2/4\rfloor$.
The value is already $2^d$ when $K^{(d-1)}$ is nonempty.
For fixed finite $b=b(K)$ it is asymptotic to $(d/(b+1))^{b+1}$
as $d$ grows.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Depth $b(K)$ & 0 & 1 & 2 & 3 & 4 & $\ge5$\\
\midrule
$H_K(4)$ & 5 & 9 & 12 & 16 & 16 & 16\\
$H_K(6)$ & 7 & 16 & 27 & 36 & 48 & 64\\
\bottomrule
\end{tabular}
\end{center}

\lead{A prescribed value}
Suppose now that the whole system is feasible. Let
$E_I(s)=\{f(s): f\in\sel_I\}$ be the values attainable at $s$.
These sets capture the effect of continuity away from $s$.
For a proposed value $x$, each test now asks whether $x\in E_I(s)$.

\begin{theorem}[Attainable values]\label{thm:pin}
Fix $s\in K$ and $1\le r\le d$. Suppose that
$y_1,\ldots,y_r\in E_{[N]}(s)$ and that $x,y_1,\ldots,y_r$ are
affinely independent. If $x\notin E_{[N]}(s)$, there is an
$I\subseteq[N]$ with
\begin{equation}\label{eq:pin}
             x\notin E_I(s),\qquad |I|\le P(d-r,b(s)).
\end{equation}
The bound is sharp for every $K,s,d,r$, even for equal-radius balls
as in \eqref{eq:norm}. In particular, for every feasible family,
\[
             E_{[N]}(s)=\bigcap_{|I|\le P(d-1,b(s))}E_I(s),
\]
with the least possible uniform test size at this point.
\end{theorem}

Indeed, if $x$ is excluded, any attainable value supplies the
case $r=1$. At an isolated point one constraint suffices. At a point
of depth one the worst number is $d$.

\lead{Data on a closed set}
Let $B\subseteq K$ be nonempty and closed. If all values on $B$
are prescribed, accumulation \emph{within} $B$ need not impose
any extra tests. Set $U=K\setminus B$ and define
\begin{equation}\label{eq:depth}
 q_K(B)=\sup\bigl(\{0\}\cup
 \{j\ge1:B\cap\overline{U\cap K^{(j-1)}}\ne\varnothing\}\bigr),
\end{equation}
where $j$ ranges over integers and the closure is taken in $K$.

\begin{theorem}[Extension from a closed set]\label{thm:data}
Fix $g\in C(B,\R^d)$. Among feasible systems on $K$, the least
$h$ for which extension of $g$ to a solution of every subsystem
with at most $h$ labels guarantees extension to a full solution is
\[
                         P(d-1,q_K(B)).
\]
This number is sharp for each $K,B,g$, even for equal-radius
balls as in \eqref{eq:norm} with any prescribed $\eta>0$.
\end{theorem}

For $B=\{s\}$ we recover $q_K(B)=b(s)$. For $B=K$ one tests
each label separately. As an intermediate example, let $K$ be
the union of $B=[-1,0]$ and $\{1/n:n\ge1\}$. Every point of $B$
has infinite depth, yet $q_K(B)=1$, so the sharp test size is $d$.
This improves on the single-point bound $2^{d-1}$ for $d\ge3$.

\subsection*{Relation to previous work}
Helly's theorem \cite{helly} gives the pointwise bound $d+1$.
For the continuous problem, Michael's selection theorem
\cite{michael} applies to lower semicontinuous maps. We use
Brown's derived mapping \cite[Theorems~1.1 and~1.2]{brown} to
reach such a map when no continuity is assumed initially.
See also Rybi\'nski \cite[Theorem~5.3]{rybinski}. Related
refinements for smooth selection play a central role in the work
of Jiang, Luli and O'Neill \cite{jlo}.

The universal upper bound $2^d$ follows already from the sharp
Lipschitz selection theorem of Fefferman and Shvartsman
\cite[Theorem~1.1 of the long version]{fs}. Here is the reduction.
Choose a continuous solution $f_I$ for each nonempty set of at most
$2^d$ labels. On $K\times[N]$ use the pseudometric
\[
 \rho((s,i),(t,j))=\max_I |f_I(s)-f_I(t)| .
\]
Here $|\cdot|$ denotes Euclidean length. Intersect each $F_i(s)$ with a fixed closed ball containing the
ranges of these finitely many solutions. The resulting values are
nonempty compact convex sets. Every set of at most $2^d$ points
has a $1$-Lipschitz selection by using the solution for its labels.
The cited theorem with target $\R^d$ and dimension bound $d$ gives
a global Lipschitz selection for $\rho$. It agrees across all
labels at each $s$ and is continuous on $K$. This proves the
universal bound. Shvartsman's sharpness examples for Lipschitz
selection \cite{shv} are discussed in \cite[Theorem~1.2 and
Section~8.1 of the long version]{fs}. Those tests restrict the
\emph{domain} of a map. Here a test removes \emph{labels} while
retaining every parameter. The reduction gives no dependence on
the accumulation levels of a fixed $K$.

For balls, Vesel\'y \cite[Theorem~5.10]{v97} proved lower
semicontinuity of feasible intersections for a fixed
finite-dimensional norm that is polyhedral, strictly convex or
two-dimensional. See also \cite{v12} on generalized centers.
An example of Kol\'a\v{r}, in the version of Holick\'y and
Kol\'a\v{r}, shows that even a three-point set can lack a
Chebyshev center in
$C([0,1],X)$ for a fixed three-dimensional space $X$
\cite[Example~5.6]{v97}. Our examples vary only one
linear functional. They determine how many balls can be necessary
to witness failure on each prescribed $K$.

\lead{Method}
In Section~\ref{sec:upper}, a factor of $k$ in the number of
constraints costs $k-1$ independent directions. A transverse
slice keeps these directions available for the next step of the
proof. In Section~\ref{sec:lower}, adjoining $k-1$ coordinates and
one convergent sequence realizes this factor. The last step
produces balls with the norm \eqref{eq:norm}. Section~\ref{sec:geometry}
separates existence from uniform control of oscillation. For fixed
Euclidean balls, $d+1$ labels suffice for existence, whereas
$2^d$ are needed for the estimate on an infinite $K$.

\section{Four balls on a convergent sequence}\label{sec:example}

Let $T=\{0\}\cup\{1/n:n\ge1\}$. At $s=1/n$ put $\sigma=(-1)^n$,
$\epsilon=1/(10n)$ and use the planar norm
\[
       \|(x,z)\|_s=\max\{|x|,|z|,|-z+\epsilon\sigma x|\}.
\]
At zero use the maximum norm. Consider four closed balls of
radius four with centers indexed by a sign $\tau\in\{-1,1\}$
and a superscript $-$ or $+$. Their values are as follows.
\[
\begin{array}{c|cc}
 &a_\tau^-&a_\tau^+\\ \hline
 s=1/n,\;\tau=\sigma &(-2\tau,-4)&(-2\tau,4-\epsilon)\\
 s=1/n,\;\tau\ne\sigma &(-2\tau,-4+5\epsilon)&(-2\tau,4-5\epsilon)\\
 s=0 &(-2\tau,-4)&(-2\tau,4)
\end{array}
\]
The four centers are continuous at zero. At $1/n$ put
$w=\epsilon(\sigma x+2)$. The two balls of sign $\sigma$ give
the following bounds from their vertical and tilted rows.
\[
\begin{array}{rll}
 a_\sigma^- : & z\le0, & z\le w,\\
 a_\sigma^+ : & z\ge-\epsilon, & z\ge w-\epsilon .
\end{array}
\]
The opposite bounds are slack when $|x|\le2$ and
$-\epsilon\le z\le 2\epsilon$. Combining $z\le0$ and $z\ge w-\epsilon$
gives $\sigma x\le-1$. Since $\sigma$ alternates, no continuous
selection is possible.

More precisely, the horizontal bounds of all four balls give
$|x|\le2$. Substituting $u=z/\epsilon$ in the displayed bounds
now gives exactly the triangle
\begin{equation}\label{eq:triangles}
                -2\le\sigma x\le-1,\qquad 1+\sigma x\le u\le0 .
\end{equation}
The other two balls impose no further restrictions. Their vertical
and tilted corrections, in units of $\epsilon$, are $u$ and
$-u+\sigma x-2$, both of magnitude at most four. At zero the
intersection is the segment $[-2,2]\times\{0\}$ in the original
coordinates.

\begin{center}\begin{minipage}{\linewidth}\centering
\setlength{\unitlength}{1pt}
\begin{picture}(338,98)
\color{accent!14}\polygon*(41,66)(105,66)(41,14)
\color{ink!12}\polygon*(233,66)(297,66)(297,14)
\color{greyline}\linethickness{.55pt}
\put(19,66){\vector(1,0){303}}\put(169,6){\vector(0,1){82}}
\put(169,14){\line(-1,0){3}}
\color{accent}\linethickness{1.1pt}\polygon(41,66)(105,66)(41,14)
\color{ink}\polygon(233,66)(297,66)(297,14)
\put(41,76){\makebox(0,0){\small $-2$}}
\put(105,76){\makebox(0,0){\small $-1$}}
\put(233,76){\makebox(0,0){\small $1$}}
\put(297,76){\makebox(0,0){\small $2$}}
\put(158,76){\makebox(0,0){\small $0$}}
\put(154,14){\makebox(0,0){\small $-1$}}
\put(181,86){\makebox(0,0){\small $u$}}
\put(329,65){\makebox(0,0){\small $x$}}
\put(93,20){\makebox(0,0){\small $\sigma=+1$}}
\put(245,20){\makebox(0,0){\small $\sigma=-1$}}
\end{picture}\par
\parbox{.93\linewidth}{\small\textbf{Figure 1.} The two triangles
in \eqref{eq:triangles} occur on alternating layers.
Rescaling the vertical coordinate leaves a gap of two between
their horizontal projections.}
\end{minipage}\end{center}

Delete either ball of sign $\tau$. Set $x=\tau$ everywhere.
Use $z=0$ except when $\sigma=\tau$ and the deleted ball is
$a_\tau^-$, in which case put $z=2\epsilon$. The correction tends to zero.
Use the two rows above for the active sign. When the other sign is active,
$w=\epsilon$. When $\tau$ is active, $w=3\epsilon$ and only one
of its balls remains. For the inactive pair the correction in
either vertical row has magnitude at most $2\epsilon+3\epsilon$,
and the horizontal distance never exceeds three. The limits at
zero satisfy all retained balls.

This example has two features used below. A vanishing perturbation
still forces a fixed inequality on $x$ after division by $\epsilon$.
Deleting a single ball allows a correction of order $\epsilon$ in
the auxiliary coordinate, which is small enough to preserve continuity.

\section{Counting constraints through derived mappings}\label{sec:upper}

\subsection{When a value survives}

For a map $A$ with closed convex values in $\R^d$, define
\[
 (\RR A)(s)=\{x\in A(s):\dist(x,A(t))\longrightarrow0
                    \text{ as }t\to s\},\qquad
 A^{[0]}=A,\qquad A^{[j+1]}=\RR A^{[j]} .
\]
Distances here are Euclidean and distance to the empty set is
infinite. The condition at an isolated point is automatic.
The sets remain closed by the distance inequality and convex by
approximating two points simultaneously. The operation preserves
inclusions. A continuous selection of $A$ survives every step, by
using its own values at nearby points. In particular,
\begin{equation}\label{eq:mono}
 I\subseteq J\quad\Longrightarrow\quad
 E_J(s)\subseteq A_J^{[j]}(s)\subseteq A_I^{[j]}(s).
\end{equation}

\begin{lemma}\label{lem:criterion}
Put $j_s=\min\{d,b(s)\}$. A system $I$ is feasible if and only if
$A_I^{[j_s]}(s)$ is nonempty for every $s$. In that case
\[
                E_I(s)=A_I^{[j_s]}(s)=A_I^{[d]}(s).
\]
Moreover any continuous choice from these sets on a closed subset
of $K$ extends to an element of $\sel_I$.
\end{lemma}
\begin{proof}
At a point with $b(s)=j<\infty$ the fiber of every map stabilizes
at stage $j$ at the latest. This is clear for $j=0$. Otherwise
there is a neighborhood containing no other point of $K^{(j)}$.
By induction the fibers on the punctured neighborhood are constant
from stage $j-1$ on. The condition used at $s$ to pass to stage
$j$ is therefore repeated unchanged in all later steps.

Consequently the stated nonemptiness condition says exactly that
$A_I^{[d]}$ is nonempty everywhere. Brown's theorem
\cite[Theorem~1.2]{brown} gives lower semicontinuity of the
$d$-th derived mapping on the interior of its nonempty domain.
Here that domain is all of $K$, and the displayed distance
condition is Brown's derived mapping in a metric range.
Michael's theorem \cite{michael} now applies since $K$ is
paracompact and the values are nonempty, closed and convex.

If a continuous choice $g$ is prescribed on a closed set $B$,
replace the derived fibers there by $\{g(s)\}$. This preserves
lower semicontinuity. At a point of $B$ use continuity along $B$
and lower semicontinuity from outside $B$. At every other point
one has an open neighborhood disjoint from $B$. Another application
of Michael's theorem gives the extension. Taking $B=\{s\}$ and
using \eqref{eq:mono} proves the equality.
\end{proof}

\Needspace{16\baselineskip}
\subsection{A minimal collection of label sets}

At a given stage and parameter, a constraint on a value can come
from several original labels together. The following elementary
choice lets us continue the argument with the largest such group.

\begin{lemma}\label{lem:min}
Let $J$ be finite and nonempty. For $I\subseteq J$ let $C_I$
be convex sets in $\R^d$ with $C_\varnothing=\R^d$ and
$C_L\subseteq C_I$ for $I\subseteq L$. Let $S$ be a nonempty
convex set disjoint from $C_J$ and meeting every $C_I$ for
$I\subsetneq J$. There are nonempty subsets $I_1,\ldots,I_k$ of
$J$ covering $J$, with $|I_1|\ge |I_i|$, and affinely independent
points $z_1,\ldots,z_k\in S$ such that
\begin{align*}
 S\cap\bigcap_{i=1}^k C_{I_i}&=\varnothing,\qquad
 z_i\in\bigcap_{\ell\ne i} C_{I_\ell},\\
 z_1&\in\bigcap_{I\subsetneq I_1} C_I,\qquad z_1\notin C_{I_1}.
\end{align*}
\end{lemma}
\begin{proof}
Among inclusion-minimal collections of nonempty subsets of $J$
whose associated sets have empty intersection with $S$, choose
one with lexicographically least nonincreasing list of cardinalities,
padding by zeros. The single set $J$ provides a candidate.
The chosen sets cover $J$, since otherwise $C_{\bigcup I_i}$
meets $S$ and lies in every chosen set.

Order them by nonincreasing size. Minimality gives a point $z_i$ of
$S$ in all sets except the $i$-th. To choose $z_1$, replace
$I_1$ by all its nonempty proper subsets. If the intersection with
$S$ were still empty, passing to a minimal subcollection would
give a strictly smaller size list. Thus $z_1$ can meet the extra
requirements. It necessarily lies outside $C_{I_1}$.

An affine dependence would, by separating the positive and
negative coefficients and normalizing, give a point in the convex
hulls of two disjoint nonempty groups of the $z_i$. For each $i$
one group omits $z_i$, so the point belongs to $C_{I_i}$. It
also belongs to $S$, a contradiction.
\end{proof}

\subsection{Preserving independent directions}

To bound the size of a group that excludes a value $x$, we also
record values $y_a$ that the whole group allows. The vectors
$y_a-x$ occupy directions that cannot be used again. The numerical
recursion is
\begin{equation}\label{eq:rec}
 P(m,j+1)=\max_{1\le k\le m+1} kP(m-k+1,j).
\end{equation}
This just fixes the first part in \eqref{eq:P} to be $k-1$.
Our aim is to justify the subtraction of $k-1$ geometrically.

\begin{lemma}\label{lem:point}
Fix $s\in K$, a nonempty $J$ and a finite stage $j$. Suppose
\begin{equation}\label{eq:point}
 x\in\bigcap_{I\subsetneq J} A_I^{[j]}(s),\qquad
 x\notin A_J^{[j]}(s),\qquad
 y_1,\ldots,y_r\in A_J^{[j]}(s),
\end{equation}
where $x,y_1,\ldots,y_r$ are affinely independent. Allow $r=0$.
Then $|J|\le P(d-r,j)$.
\end{lemma}
\begin{proof}
At stage zero one original constraint excludes $x$, so $|J|=1$.
Assume the result at stage $j-1$. If $x$ was already excluded
there, the hypotheses persist at that stage and the claim follows
by monotonicity of $P$ in $j$. Otherwise there are $\delta>0$ and
$t_n\to s$ such that
\begin{equation}\label{eq:avoid}
          \overline B(x,\delta)\cap A_J^{[j-1]}(t_n)=\varnothing .
\end{equation}
For every proper $I\subsetneq J$ take
$x_{I,n}\in A_I^{[j-1]}(t_n)$ tending to $x$. For each $a$ take
$y_{a,n}\in A_J^{[j-1]}(t_n)$ tending to $y_a$. Discard finitely
many terms if necessary. All these approximations follow from
\eqref{eq:point} along the same sequence.

\lead{One slice for all proper subsets}
Let $\pi$ be orthogonal projection onto
$V=\operatorname{span}\{y_a-x:1\le a\le r\}$. The projected points
$\pi x,\pi y_1,\ldots,\pi y_r$ form a full simplex in $V$. Choose
a point $p$ in its relative interior close enough to $\pi x$ that
its lift with the same barycentric coordinates belongs to
$B(x,\delta)$. Define
\[
                S=\overline B(x,\delta)\cap\pi^{-1}(p).
\]
For large $n$, this one slice meets $A_I^{[j-1]}(t_n)$ for every
proper $I$. Indeed the barycentric coordinates of $p$ in the
simplex with vertices $\pi x_{I,n},\pi y_{1,n},\ldots,\pi y_{r,n}$
remain positive and converge to the chosen coordinates, by
continuity of matrix inversion. The corresponding convex combination
before projection lies in the ball and belongs to
$A_I^{[j-1]}(t_n)$ by \eqref{eq:mono}. There are just finitely many
$I$. Also $p,\pi y_{1,n},\ldots,\pi y_{r,n}$ are still affinely
independent. When $r=0$ take $\pi=0$ and $S=\overline B(x,\delta)$.

\lead{Counting the new directions}
Fix such an $n$ and apply Lemma~\ref{lem:min} to
$C_I=A_I^{[j-1]}(t_n)$ and $S$, using \eqref{eq:avoid}.
The resulting list
\[
                 z_1,\ldots,z_k,y_{1,n},\ldots,y_{r,n}
\]
is affinely independent. Projecting an affine dependence forces
all coefficients of the $y_{a,n}$ to vanish and the coefficients
of the $z_i$ to sum to zero, since every $\pi z_i=p$.
Independence in the slice finishes the argument.

All points on the list except $z_1$ belong to $C_{I_1}$.
In particular, $z_1$ is excluded by $C_{I_1}$ but belongs to
$C_I$ for every proper $I\subsetneq I_1$. Thus at $t_n$ we can
apply the induction hypothesis to $I_1$ with $z_1$ in place of
$x$ and $r+k-1$ comparison points. Since $k-1\le d-r$,
\[
  |J|\le k|I_1|\le kP(d-r-k+1,j-1)\le P(d-r,j)
\]
by \eqref{eq:rec}. This includes $k=1$.
\end{proof}

\begin{proof}[Upper bounds in Theorems~\ref{thm:main} and~\ref{thm:pin}]
For an infeasible family Lemma~\ref{lem:criterion} gives a point
$s$ with an empty fiber at stage $j=j_s$. Choose an inclusion-minimal
$J$ with $A_J^{[j]}(s)=\varnothing$. Apply Lemma~\ref{lem:min}
with $S=\R^d$ and $C_I=A_I^{[j]}(s)$. For $I_1$ the point $z_1$
and the $k-1$ remaining points satisfy Lemma~\ref{lem:point}. Thus
\[
 |J|\le kP(d-k+1,j)\le P(d,j+1)\le P(d,b(K)+1).
\]
This $J$ is infeasible by \eqref{eq:mono}.

For a feasible system and a rejected value $x$, choose $J$ minimal
with $x\notin E_J(s)$. By Lemma~\ref{lem:criterion}, the hypotheses
of Lemma~\ref{lem:point} hold at $j_s$ with the given $r$ points.
This gives $|J|\le P(d-r,j_s)=P(d-r,b(s))$.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{thm:data}]
Write $q=q_K(B)$ and $A=A_{[N]}$. Assume that every test of
size at most $P(d-1,q)$ admits an extension of $g$. If $q\ge d-1$,
Theorem~\ref{thm:pin} gives $g(s)\in E_{[N]}(s)$ on $B$, and
Lemma~\ref{lem:criterion} gives the extension.

Suppose $q<d-1$. We claim that $g(s)\in A^{[q]}(s)$ on $B$.
Otherwise choose a minimal $J$ excluding $g(s)$ at stage $q$.
A full solution supplies a different value in $A_J^{[q]}(s)$.
Lemma~\ref{lem:point} with $r=1$ gives $|J|\le P(d-1,q)$,
contradicting survival of the extension for this test.

Define a map with fibers $\{g(s)\}$ on $B$ and $E_{[N]}(s)$ on
$U=K\setminus B$. It has nonempty closed convex values and is
lower semicontinuous on $U$ by Lemma~\ref{lem:criterion} and
Brown's theorem. If $q=0$, $B$ is open as well as closed.
Otherwise \eqref{eq:depth} gives a neighborhood of $B$ disjoint
from $U\cap K^{(q)}$. At points $t$ of $U$ in this neighborhood,
$b(t)\le q-1$, so
$E_{[N]}(t)=A^{[q-1]}(t)$ by Lemma~\ref{lem:criterion} and
stabilization. Thus $g(s)\in A^{[q]}(s)$ implies
$\dist(g(s),E_{[N]}(t))\to0$ as $t\to s$ from $U$.
Together with continuity on $B$ this gives lower semicontinuity
everywhere. Michael's theorem supplies the required extension.
\end{proof}

\begin{corollary}\label{cor:cc}
The Helly number for finite families of closed $C$-convex subsets of
$C(K,\R^d)$ with the uniform topology is $P(d,b(K)+1)$. Here
$C$-convexity means closure under $pf+(1-p)g$ for
$p\in C(K,[0,1])$ and $f,g$ in the set \cite[pp.~188--189]{rybinski}.
\end{corollary}
\begin{proof}
By P\'ales and Zeidan \cite[Theorem~4.2, formula~(4.7)]{pz},
for each nonempty closed $C$-convex set $D$, the evaluation sets
$F(s)=\{u(s):u\in D\}$ are closed and convex, and $D$ is exactly
the set of continuous selections of $F$. Theorem~\ref{thm:main}
gives the upper bound. An empty member is detected immediately.
The balls in that theorem are closed and $C$-convex, proving sharpness.
\end{proof}

\Needspace{15\baselineskip}
\section{Sharp examples with one varying linear functional}\label{sec:lower}

We construct systems on products of $T$ and transfer them to the
specified space $K$. At each step one original inequality gives
rise to a group of new constraints. A positive linear combination of the constraints
in an active group recovers the original inequality in the limit. Omitting
any member of the group prevents that inference.

\subsection{Adding a block of coordinates}

On a nonempty compact metric space $L$, start with $N$ inequalities
\begin{equation}\label{eq:old}
             a_i(s)x(s)\le b_i(s),\qquad x\in C(L,\R^m).
\end{equation}
The rows $a_i$ are continuous and nowhere zero, and $b_i$ are
continuous. Suppose for each $i$ we have a continuous $x^{(i)}$
satisfying all inequalities except possibly $i$. We also allow
a finite list of full solutions. Call all these functions witnesses.
For the prescribed-value problem the initial system is feasible,
and the $x^{(i)}$ take a specified value that no full solution
can take. This is why we keep both kinds of witnesses.

\begin{lemma}\label{lem:lift}
For each $k\ge1$ there is a system on $L\times T$ in dimension
$m+k$ with $(k+1)N$ constraints labeled $(i,j)$, $0\le j\le k$,
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every continuous solution $(x,z)$, the function
$s\mapsto x(s,0)$ solves \eqref{eq:old}.
\item Each listed full solution $u$ lifts to $(u,0)$, independent
of the new parameter.
\item After deletion of $(i,j)$ there is a solution with first
component $x^{(i)}$ on every layer and last component zero at
the zero layer.
\end{enumerate}
The new constraints may be continuous affine inequalities with
nowhere zero rows, or equal-radius balls of the form \eqref{eq:norm}
for any prescribed $\eta>0$.
\end{lemma}

\begin{proof}
Choose $i(n)$ visiting each of the $N$ labels infinitely often.
At $1/n$ call $i=i(n)$ active and put $\epsilon=\epsilon_*/n$,
where $\epsilon_*>0$ will be small. At zero put $\epsilon=0$.
For $c>0$ use the $k+1$ forms
\[
          \psi_j(z)=z_j\quad(1\le j\le k),\qquad
          \psi_0(z)=-c\sum_{j=1}^k z_j .
\]
On an active layer we wish to impose
\begin{equation}\label{eq:active}
 z_j\le0\quad(1\le j\le k),\qquad
             \psi_0(z)+\epsilon a_i(s)x\le\epsilon b_i(s).
\end{equation}
These imply $a_i(s)x\le b_i(s)$ because $\psi_0(z)\ge0$.
Taking the limit along each active subsequence proves (i).

For (iii), after deleting $(l,j)$ set $x=x^{(l)}$ on all layers.
Use $z=0$ except when $i=l$ and $j>0$, in which case take
\begin{equation}\label{eq:repair}
         z=\frac{\epsilon}{c}\big(a_l(s)x^{(l)}(s)-b_l(s)\big)_+e_j .
\end{equation}
The added coordinate offsets the excess in the last inequality
of \eqref{eq:active}. If $j=0$ and $i=l$, that inequality is
absent. If $i\ne l$, the active inequality already holds for
$x^{(l)}$. For (ii) take $x=u$ and $z=0$. These functions are
continuous because $z=O(\epsilon)$ uniformly in $s$.

\lead{Affine version}
Take $c=1$. Use \eqref{eq:active} in the active group and
$\psi_j(z)\le C\epsilon$ for all other groups. At zero use
$\psi_j(z)\le0$ in every group. These rows are continuous and
nowhere zero. A single sufficiently large $C$ works for the finite
list of witnesses, by \eqref{eq:repair} and compactness.

\lead{Ball version}
If $k=1$ take $c=1$. If $k\ge2$ choose
\[
          c=(1+\tau)/k,\qquad 0<\tau<\min\{1,\eta/2\}.
\]
Put $h_j=e_j$ for $j\ge1$ and $h_0=-\mathbf1/(kc)$.
Then $\psi_j(h_j)=1$ and $|\psi_p(h_j)|\le1$ for all $p,j$.
For $k\ge2$ the latter inequality is strict whenever $p\ne j$.

At each positive layer use the same norm for all groups,
\begin{equation}\label{eq:tilt}
 \|(x,z)\|_{s,n}=\max\{\ninf x,\ninf z,
                         |\psi_0(z)+\epsilon a_i(s)x|\}.
\end{equation}
Omit the perturbation at zero. This is continuous across the layers.
The extra row has $\ell_1$ norm $kc+\epsilon\|a_i(s)\|_1$, at
most $1+\eta$ when $\epsilon_*$ is sufficiently small.

Choose continuous horizontal centers $p_l$ so that for every
witness $u$ and every $s,l$,
\begin{equation}\label{eq:margin}
                    a_l(s)(u(s)-p_l(s))\ge1 .
\end{equation}
For example take $p_l=-M a_l^\top/|a_l|^2$ with $M$ large, using
the Euclidean norm for the row in the denominator. The nonvanishing
assumption and compactness give bounded continuous centers. Choose
$R>1+\max_{s,l,u}\ninf{u(s)-p_l(s)}$. The ball labeled $(l,j)$
has radius $R$ and center
\begin{equation}\label{eq:centers}
 \left(p_l,-(R-\epsilon D_{lj})h_j\right),\qquad
 D_{lj}=\begin{cases}
 b_i-a_ip_i & l=i,\ j=0,\\
 0          & l=i,\ j>0,\\
 C          & l\ne i .
 \end{cases}
\end{equation}
At zero the second component is $-Rh_j$. Dependence on $s$ is
suppressed. These centers are continuous on $L\times T$.

For $j>0$ in the active group the upper $j$-th coordinate bound
is $z_j\le0$. For $j=0$ the upper bound on the extra row is
\[
 \psi_0(z)+R-\epsilon(b_i-a_ip_i)+\epsilon a_i(x-p_i)\le R .
\]
This yields exactly the last inequality of \eqref{eq:active}.
Thus (i) holds. We verify all other rows for (ii) and (iii).

The horizontal bounds hold by the choice of $R$. For an inactive
group $l$, each vertical form evaluated at $(x-p_l,z)$, including
the tilted form, has magnitude at most $C_0\epsilon$ for some
uniform $C_0$ independent of $C$ and $\epsilon_*$. Indeed we can take
\[
 C_0=c^{-1}\max_{s,l}(a_l(s)x^{(l)}(s)-b_l(s))_+
       +\max_{s,i,l,u}|a_i(s)(u(s)-p_l(s))|.
\]
The first term bounds every $|\psi_j(z)|/\epsilon$ by
\eqref{eq:repair}, since $c\le1$ and at most one coordinate is
nonzero. The second bounds the added tilt after division by
$\epsilon$. Choose $C>C_0$
and then $\epsilon_*$ small enough that $R-C\epsilon\ge0$.
The shift in \eqref{eq:centers} adds at most $R-C\epsilon$ in
absolute value to any such row.

For an active ball $(i,j)$ the principal upper bound holds by the
construction of the witnesses. The opposite bound has slack $2R$
at $\epsilon=0$. When $k\ge2$, every other vertical row has slack
at least $R(1-|\psi_p(h_j)|)>0$ at zero. All changes are uniformly
$O(\epsilon)$, so a single small $\epsilon_*$ suffices.

For $k=1$ the two vertical rows on the displacement from the active
center have the form $v$ and $-v+\epsilon a_i(x-p_i)$. At zero
the principal row equals $R$ and the other equals $-R$.
Their sum is nonnegative by \eqref{eq:margin}. The principal upper
bound therefore implies the other lower bound. The two remaining
bounds have strict slack at zero. This verifies the scalar case
and proves the lemma.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Placing the construction at a specified point}

\begin{lemma}\label{lem:transfer}
If $s_0\in K^{(q)}$ for a finite $q\ge0$, a closed copy of $T^q$
in $K$ can be chosen with origin $s_0$. If $q\ge1$, $U$ is open
and $s_0\in\overline{U\cap K^{(q-1)}}\setminus U$, the rest of
the copy may be placed entirely in $U$.

On any nonempty closed subset $A$ of $K$, an equal-radius ball
system of the form \eqref{eq:norm} extends to $K$ with the same
radius and the same $\eta$, preserving any finite list of
solutions of specified subfamilies on $A$.
\end{lemma}
\begin{proof}
For $q=0$ take the singleton. Otherwise take distinct points
$s_n\in K^{(q-1)}$ tending to $s_0$ with successive distances to
$s_0$ decreasing by a factor greater than four. Choose disjoint
closed neighborhoods of $s_n$ of diameters tending to zero,
avoiding $s_0$ and contained in balls about $s_n$ of radius
$\dist(s_n,s_0)/3$. In the relative version choose the $s_n$
in $U\cap K^{(q-1)}$ and their closed neighborhoods inside $U$.
Finite derivatives agree locally at interior
points, by induction. Each neighborhood therefore contains a
closed copy of $T^{q-1}$ by the inductive hypothesis. The union
of these copies with $s_0$ is compact.

To see that it is $T^q$, partition $T^q$ minus its origin according
to the largest positive coordinate $1/n$ and the first index
attaining it. Each piece is clopen and is a product of $q-1$ tails
of $T$, hence a copy of $T^{q-1}$. All but finitely many pieces
lie in any neighborhood of the origin. Matching the pieces to
the preceding copies gives the required homeomorphism.

Now let $A\subseteq K$ be any nonempty closed set. Extend the row $\ell$ coordinatewise
by Tietze's theorem and divide the extended row $v$ by
$\max\{1,\|v\|_1/(1+\eta)\}$. This gives \eqref{eq:norm} on $K$
without changing the norm on $A$. Extend all centers $a_i$ and
all listed solutions $u_l$ coordinatewise as well, writing tildes
for these provisional extensions. For common radius $R>0$,
let $I_l$ be the labels satisfied by the listed solution $u_l$ that
we want to preserve, and put
\[
 M(t)=\max\left(\{1\}\cup
 \{\|\widetilde u_l(t)-\widetilde a_i(t)\|_t/R : i\in I_l,\ l
                      \text{ listed}\}\right).
\]
It is continuous and equals one on $A$. Divide all extended centers
and solutions by $M(t)$. Homogeneity proves the desired inequalities
on $K$. Any new full solution still restricts to a full solution
of the original system on $A$. For radius zero, equalities between
the listed functions can instead be preserved by using the same
extension for identical functions.
\end{proof}

\subsection{Sharpness of the three test sizes}

\begin{proof}[Sharpness in Theorem~\ref{thm:main}]
Choose a balanced positive partition $d=m_0+\cdots+m_q$ with
$q+1=\min\{d,b(K)+1\}$. First suppose $q\ge1$. At a single point
start with $m_0+1$ inequalities
\[
               x_j\le0\quad(1\le j\le m_0),\qquad
               -\sum_j x_j\le-1 .
\]
They are inconsistent. Deleting the $j$-th coordinate bound allows
$e_j$, and deleting the last inequality allows zero. Apply
Lemma~\ref{lem:lift} in its affine form for $m_1,\ldots,m_{q-1}$
and in its ball form for $m_q$. On $T^q$ the number of balls is
$\prod_{\nu=0}^q(1+m_\nu)$. Every single deletion admits a
solution, while a full solution would descend to the inconsistent
initial system. Apply Lemma~\ref{lem:transfer} to all deletion
solutions at any point of $K^{(q)}$.

If $q=0$ and $d=1$, take two disjoint intervals as constant balls.
For $q=0$ and $d\ge2$ use $\psi_j,h_j,c$ of the ball construction
with $k=d$ and no horizontal coordinates. In the constant norm
$\max\{\ninf z,|\psi_0(z)|\}$ take centers $-h_j$ and radius
$1-\delta$ for small $\delta>0$. Membership in all balls forces
$\psi_j(z)\le-\delta$ for all $j$, impossible since
$\psi_0+c\sum_{j=1}^d\psi_j=0$. After deleting ball zero take
$z=-\delta\mathbf1$. After deleting ball $j>0$ take $z_l=-\delta$
for $l\ne j$ and $z_j=(d-1+1/c)\delta$. The retained principal
upper bounds hold, and all other bounds persist by strict slack
at $\delta=0$. Constant functions give the required witnesses.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{thm:pin}]
Let $q=\min\{d-r,b(s)\}$. If $q=0$, one constant cube suffices
to exclude $2e_1$ while allowing $0,e_2,\ldots,e_r$ at $s$.
Otherwise partition $d-r$ into $q$ balanced positive parts.
Start at a point in $\R^r$ with only $x_1\le0$. List
$0,e_2,\ldots,e_r$ as full solutions, and $e_1$ as the solution
after deletion. Apply Lemma~\ref{lem:lift} once for each part,
using balls in the last step. The $r$ full solutions persist with
zero coordinates appended. Every deletion allows $e_1$ at the
origin of $T^q$, while a full solution taking that value would
contradict $x_1\le0$ upon descent. Transfer the system to $K$ with
origin at $s$, preserving all these functions on the copy.
The $r+1$ values are affinely independent, and there are exactly
$P(d-r,b(s))$ balls.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{thm:data}]
Put $p=\min\{d-1,q_K(B)\}$. If $p=0$, take one constant unit cube
missing $g(s)$ at some $s\in B$. The system is feasible and $g$
extends without constraints by Tietze's theorem.

For $p\ge1$, choose $s_0\in B\cap\overline{U\cap K^{(p-1)}}$
by \eqref{eq:depth}. By Lemma~\ref{lem:transfer} there is a
closed copy $D$ of $T^p$ with $D\cap B=\{s_0\}$ and origin $s_0$.
On $D$ take the preceding construction with $r=1$ and $p$ blocks
partitioning $d-1$. It has $P(d-1,p)$ balls, a full solution taking
value zero at $s_0$, and a solution after each deletion taking
value $e_1$ there. No full solution takes $e_1$ at $s_0$.

Extend the row, centers and listed solutions to $A=D\cup B$
by their respective values at $s_0$ on all of $B$. These extensions
are continuous by pasting on two closed sets. Apply
Lemma~\ref{lem:transfer} to $A$ and then translate the centers
and all solutions by a common continuous extension of $g-e_1$
from $B$ to $K$. Each deletion now allows $g$ on $B$. A full
extension would, after undoing the translation and restricting
to $D$, take the forbidden value at $s_0$.
\end{proof}

\Needspace{12\baselineskip}
\section{Geometry and control of the selection}\label{sec:geometry}

Consider an arbitrary continuous family of norms $\|\cdot\|_s$ on
$\R^d$. Continuity means joint continuity in $(s,v)$, so compactness
of $K$ and of the Euclidean unit sphere gives uniform norm
equivalence. A closed ball of center $a_i\in C(K,\R^d)$ and radius
$R_i\ge0$ in the supremum norm of this family imposes the constraints
\[
                   \|f(s)-a_i(s)\|_s\le R_i \quad(s\in K).
\]
The Helly number of balls below always concerns finite families.
It is the least $h$ such that every family with empty intersection
has a subfamily of at most $h$ balls with empty intersection.

\subsection{How many facets are needed?}

\begin{proposition}\label{prop:facets}
If every fiber unit ball is a polytope with at most $2d$ facets,
the Helly number of balls is two. Among families of polyhedral norms in dimension $d\ge2$,
the least uniform facet bound permitting the full value $H_K(d)$ is $2d+2$.
\end{proposition}
\begin{proof}
By central symmetry the facet inequalities come in pairs. Boundedness
requires at least $d$ independent normals, so each fiber norm can
be written as $\|v\|_s=\ninf{A_s v}$ with $A_s$ an invertible
$d\times d$ matrix. We need no continuous choice of the matrices.

Suppose the balls intersect pairwise. At each $s$, in the coordinates
of $A_s$, the balls become boxes. Their common intersection is
nonempty by the interval property in each coordinate. Let $Q(s)$
denote the intersection in the original coordinates. For $s_n\to s$
and $x\in Q(s)$ we prove $\dist(x,Q(s_n))\to0$. From any subsequence
extract one along which $A_{s_n}\to A$, using uniform boundedness.
The limiting matrix represents $\|\cdot\|_s$ and is invertible.
The common boxes have lower endpoints given by coordinatewise maxima
of $A_{s_n}a_i(s_n)-R_i\mathbf1$, and similarly upper endpoints
given by minima with the plus sign. They converge to the endpoints
computed with $A$ at $s$. Clipping $Ax$ to the moving intervals
therefore gives points converging to $Ax$. Applying $A_{s_n}^{-1}$
gives the desired approximations. This proves lower semicontinuity
and Michael's theorem gives a solution. Two disjoint balls show
sharpness. Finally $H_K(d)\ge d+1$ and \eqref{eq:norm} uses at most
$d+1$ opposite pairs of facets.
\end{proof}

\subsection{Exact and approximate feasibility}

\begin{proposition}\label{prop:approx}
If every $d+1$ or fewer balls intersect, then for every $\epsilon>0$
there is a continuous $f$ satisfying all the bounds $R_i+\epsilon$.
The uniform number $d+1$ is sharp for this conclusion over continuous
norm families. If the fiber norms at all nonisolated points are
strictly convex, the original radii suffice.
\end{proposition}
\begin{proof}
By Helly's theorem each pointwise intersection $Q(s)$ is nonempty.
A fixed value in $Q(s)$ satisfies the enlarged bounds in some
neighborhood of $s$. A finite partition of unity glues the local
constant choices by convexity. Sharpness follows from the constant
$d+1$-ball example in the proof of Theorem~\ref{thm:main}, where
a sufficiently small enlargement preserves infeasibility.

For exact feasibility assume strict convexity at nonisolated
points. We may take the family nonempty and all radii positive,
since a zero radius already specifies the solution. For a nonisolated
$s$, take $x\in Q(s)$ and $s_n\to s$. From any subsequence one
can extract a further subsequence with points $z_n\in Q(s_n)$
converging to $z\in Q(s)$, by the bound furnished by one ball.
If $x=z$ we are done. Otherwise for each $0<\lambda<1$ the point
$(1-\lambda)z+\lambda x$ is strictly inside every limiting ball,
so it belongs to $Q(s_n)$ eventually along that subsequence.
Letting $\lambda\uparrow1$ proves lower semicontinuity.
Apply Michael's theorem again.
\end{proof}

For the fixed Euclidean norm the exact test size is therefore at
most $d+1$. Equality holds even for equal radii. Take the $d+1$
constant centers at the vertices of a regular simplex inscribed
in the unit sphere about zero. The mean squared distance from $x$
to the vertices is $1+|x|^2$, while each facet fits in a ball
of radius strictly less than one about its centroid. Choose a
common radius between the facet radius and one.

In particular, when $H_K(d)>d+1$, the equal balls in
Theorem~\ref{thm:main} have a common point after any positive
increase in radius. Their centers have circumradius exactly the
given radius, and no continuous function attains it.

\subsection{A quantitative distinction}

The reduction to the Lipschitz selection theorem also controls
oscillation. We show why a smaller test size can lose this extra
information even on a single convergent sequence.

\begin{theorem}\label{thm:osc}
Let $K$ be infinite and $d\ge2$. For each nonempty $I$ with
$|I|\le h$ suppose a particular $f_I\in\sel_I$ is given. The
least $h$ for which one can always find $f\in\sel_{[N]}$ satisfying
\begin{equation}\label{eq:osc}
 |f(s)-f(t)|\le C\max_{1\le |I|\le h}|f_I(s)-f_I(t)|
                       \qquad(s,t\in K)
\end{equation}
with a finite $C$ uniform over the systems and the given witnesses
is $2^d$.
Even for feasible systems of equal-radius balls, the threshold
is $2^d$ both for the class \eqref{eq:norm} with any fixed
$\eta>0$ and for the fixed Euclidean fiber norm. In either case,
for each smaller $h$ and each proposed $C$, one can choose a
family of $2^d$ balls and test solutions for which no full solution
satisfies \eqref{eq:osc}.
\end{theorem}
\begin{proof}
For $h=2^d$ the reduction in the introduction gives
\eqref{eq:osc} with $C$ depending only on $d$.

\lead{A finite obstruction}
Fix $1\le h<2^d$ and $C>0$. Take the minimally infeasible system of
$2^d$ balls constructed on $T^{d-1}$ with all blocks of size one.
Choose witnesses $f_I$ for the tests of size at most $h$. The
pointwise intersections $Q(s)$ are nonempty by Helly's theorem,
since $2^d-1\ge d+1$. They are compact. In the compact product
$\prod_s Q(s)$, each inequality in \eqref{eq:osc} is closed. If
all held for one point of the product, it would define a continuous
solution, since there are finitely many continuous witnesses.
Consequently some finite list of inequalities already has no
solution. Write $s_1,\ldots,s_M$ for the distinct parameters involved.

Put $\rho_{jk}=\max_I|f_I(s_j)-f_I(s_k)|$, with the maximum
over the given tests. There are no $v_j\in Q(s_j)$ with
$|v_j-v_k|\le C\rho_{jk}$ for all $j,k$.

\lead{Transfer to an infinite space}
Choose distinct $t_1,\ldots,t_M\in K$ and continuous
$\phi_j:K\to[0,1]$ with mutually disjoint supports and
$\phi_j(t_j)=1$. Choose continuous $\theta_j:K\to[0,1]$ equal to
one on $\operatorname{supp}\phi_j$, again with mutually disjoint
supports. Such functions exist by taking two nested balls about
each of the finitely many points. Use the continuous row
$\sum_j\theta_j(t)\ell(s_j)$ in \eqref{eq:norm}. Replace each center
and each witness $u$ by $t\mapsto\sum_j\phi_j(t)u(s_j)$, leaving
the radius unchanged. On a support, all relevant displacements
are scaled by the same number in $[0,1]$ in the sampled norm.
Off the supports all displacements vanish. Thus these witnesses
pass their tests. The same construction with arbitrary
$v_j\in Q(s_j)$ gives a continuous full solution $\sum_j\phi_j v_j$.

Any solution satisfying \eqref{eq:osc} would, by restriction to the
$t_j$, solve the forbidden finite list. This rules out every
uniform $C$ for the smaller test size in the first class.

\lead{Fixed Euclidean balls}
At each $s_j$, write each original ball constraint as a finite
list of halfspaces $n\cdot v\ge b$ with $|n|=1$. This is possible
by \eqref{eq:norm}, omitting any zero row. We may relax every
right side to $b-\delta$ with a common $\delta>0$ and still
have no array satisfying the displacement bounds $C\rho_{jk}$.
Indeed the coordinate bounds keep all such arrays bounded for
$0<\delta\le1$. A sequence of arrays for $\delta\downarrow0$
would have a limit along a subsequence, contrary to the finite
obstruction.

Make a separate copy of sample $j$ for each halfspace, retaining
its label $i$ and all $2^d$ original labels. At this copy give
label $i$ the Euclidean ball of radius $R$ centered at
$(R+b-\delta)n$. Give every other label the ball of radius $R$
centered at zero. The first ball lies in the relaxed halfspace.
It contains any fixed $v$ satisfying $n\cdot v\ge b$ once $R$
is large, since
\[
 |v-(R+b-\delta)n|^2-R^2
 = |v-(b-\delta)n|^2-2R(n\cdot v-b+\delta).
\]
At every copy of $j$ retain the same test values $f_I(s_j)$
and one fixed full value $w_j\in Q(s_j)$. A common $R$ works
for all required incidences by finiteness. In particular, at a
copy for label $i$, only tests containing $i$ need meet the
ball with nonzero center.

Place the copies at distinct points of $K$ and use the same
disjointly supported interpolation as above, now with the fixed
Euclidean norm. The $w_j$ give a continuous full solution.
For each fixed $I$, its test function has the same value
at all copies of sample $j$.
Hence \eqref{eq:osc} forces any controlled solution to have a
single value $v_j$ on these copies. It satisfies every relaxed
halfspace at $j$ and all bounds $|v_j-v_k|\le C\rho_{jk}$,
a contradiction.
\end{proof}

For $d=2$ one can see the obstruction with only two samples in
Section~\ref{sec:example}. For each proper test use any one of its
available deletion witnesses. Between $1/n$ and $1/(n+1)$ each
witness moves by at most $1/(5n)$, whereas the first coordinate of
any common choice moves by at least two. Thus $C\ge10n$ for these
samples. This calculation uses the stated witnesses. Theorem~\ref{thm:osc}
requires a bound for every given collection of test solutions.

\lead{Comparison with the metric finiteness principle}
For unrestricted closed convex constraints, the oscillation lower
bound can also be deduced from \cite[Theorem~1.2 of the long
version]{fs}. To see this, take a metric example there with
target $\R^d$ and dimension bound $d$. By compactness of the
product of its values, a finite set $M$ already excludes a
selection with Lipschitz constant $C\sqrt d$. Place the points
of $M$ at distinct sites of $K$. Use one label per site, imposing
the given value set there and no restriction elsewhere. Each
test on fewer than $2^d$ labels has a $1$-Lipschitz selection on
its sites in the original metric $\rho$. Extend each scalar
coordinate $u$ from the tested sites $I$ to $M$ by
$\min_{a\in I}(u(a)+\rho(a,\cdot))$. This gives test values with
Lipschitz constant at most $\sqrt d$. Interpolate by disjoint
bumps as above. A solution obeying \eqref{eq:osc} would violate
the choice of $M$. The proof of Theorem~\ref{thm:osc} additionally
keeps the number of labels at $2^d$ and realizes the obstruction
by equal-radius balls.

\lead{Finite checks}
The source contains a standard-library Python program. It checks the
integer recursion against partitions, verifies the four-ball example
by intersecting its supporting lines, and tests all ordered
partitions with at least two blocks and total dimension at most five.
For each partition it checks the two kinds of witnesses on the
zero layer and one visit to each active group at every step. It also checks the conversion to Euclidean balls on rational
two-sample examples. The limit arguments and the upper bounds
are independent of these computations.

\clearpage
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\begingroup
\small
\setlength{\bibsep}{7pt}

\endgroup
\end{document}